\documentclass[11pt]{article}
\usepackage[a4paper,margin=1in]{geometry}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,microtype}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{graphicx,cite,needspace}
\usepackage[hidelinks]{hyperref}
\usepackage[capitalise,nameinlink,noabbrev]{cleveref}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\numberwithin{equation}{section}
\DeclareMathOperator{\Ein}{Ein}
\DeclareMathOperator{\len}{len}
\DeclareMathOperator{\cost}{cost}
\DeclareMathOperator{\ord}{ord}
\DeclareMathOperator{\Span}{span}
\DeclareMathOperator{\poly}{poly}
\DeclareMathOperator{\rank}{rank}
\newcommand{\Q}{\mathbb Q}
\newcommand{\Z}{\mathbb Z}
\newcommand{\E}{\mathbb E}
\newcommand{\Id}{\mathrm{Id}}
\newcommand{\cE}{\mathcal E}
\newcommand{\cK}{\mathcal K}
\newcommand{\cL}{\mathcal L}
\newcommand{\cV}{\mathcal V}
\newcommand{\cM}{\mathcal M}
\newcommand{\cI}{\mathcal I}
\newcommand{\cS}{\mathcal S}
\newcommand{\cP}{\mathcal P}
\newcommand{\cG}{\mathcal G}
\newcommand{\ts}{\mathsf T}
\newcommand{\Xpar}{\mathsf X}
\newcommand{\fall}[2]{(#1)_{\underline{#2}}}
\newcommand{\se}{\mathrm{sec}}
\newcommand{\reg}{\mathrm{reg}}
\newcommand{\one}{\mathbf 1}
\newcommand{\Iref}{\textup{I}}
\newcommand{\IIref}{\textup{II}}
\newcommand{\negl}{L^{-\infty}}
\newcommand{\vdep}{\operatorname{v}}
\newcommand{\ki}{k_*}
\newcommand{\Xp}{X_{\mathrm{in}}}
\newcommand{\Xs}{X_{\mathrm{s}}}
\newcommand{\Xm}{X_{\max}}
\newcommand{\Jmax}{J_{\mathrm{out}}}
\newcommand{\Scal}{\mathsf S}
\newcommand{\tw}{\mathfrak u}
\newcommand{\Bet}{\Delta_\beta}
\newcommand{\col}[1]{\begin{pmatrix}#1\end{pmatrix}}
\hypersetup{pdftitle={Euler's constant and Gompertz's constant are algebraically independent},pdfauthor={Qiyuan Gu}}

\title{Euler's constant and Gompertz's constant\\are algebraically independent}
\author{Qiyuan Gu\thanks{University of Chicago, Chicago, IL, USA. Email: \texttt{phoenix1203@uchicago.edu}.}}
\date{}

\begin{document}
\maketitle

\begin{abstract}
We prove that Euler's constant $\gamma$ and Gompertz's constant $\delta$ are algebraically independent over~$\Q$. We realize polynomials in $-\gamma$, $e^{-1}\delta$ and $e^{-1}$ as Laplace transforms of translated convolution integrals. Interpolation in the winding number imposes a divisibility condition on the translations. We recover it after analytic continuation by comparing the Green functions of nested intervals, which allows us to apply arithmetic interpolation at infinity.
\end{abstract}

\section{Introduction}

Euler's work on the harmonic series and on divergent series led him, respectively, to
\[
 \gamma=\lim_{n\to\infty}\left(\sum_{j=1}^{n}\frac1j-\log n\right)
 \qquad\text{and}\qquad
 \delta=\int_0^\infty\frac{e^{-t}}{1+t}\,dt .
\]
The second, now called Gompertz's constant or the Euler--Gompertz constant, is the value Euler assigned to the divergent series $1-1!+2!-3!+\cdots$. Lagarias~\cite[\S\S2.2, 2.5 and (3.5.11)]{Lagarias} surveys their history and gives Hardy's identity
\begin{equation}\label{eq:hardy}
 \gamma+e^{-1}\delta=\int_0^1\frac{1-e^{-t}}{t}\,dt .
\end{equation}
The integral is the value of an $E$-function at~$1$. Its algebraic independence from $e$ implies that at least one of $\gamma$ and $\delta$ is transcendental~\cite[Corollary~3]{HP}. More generally, for algebraic $z\notin(-\infty,0]$ and the principal logarithm, Rivoal~\cite[Theorem~2(ii)]{Rivoal} proved that the numbers
\[
 \gamma+\log z,\qquad e^z,\qquad \int_0^\infty\frac{e^{-t}}{t+z}\,dt
\]
generate a field of transcendence degree at least two over $\Q$. At $z=1$, this leaves open the possibility that $\gamma$ and $\delta$ satisfy a polynomial relation and $e$ supplies the second independent number.

OpenAI~\cite[Corollary~131.2]{ATC} proved that $\gamma$ and $\log(2\pi)$ are algebraically independent over the field generated by ordinary periods, and subsequently proved the transcendence of $\gamma$ by arithmetic interpolation~\cite{II}. We prove the following theorem.

\begin{theorem}\label{thm:main}
The numbers $\gamma$ and $\delta$ are algebraically independent over~$\Q$. In particular, Gompertz's constant is transcendental.
\end{theorem}

\Needspace{8\baselineskip}
Fres\'an and Jossen~\cite[Corollary~12.8.9]{FJ} showed that the exponential period conjecture implies the algebraic independence of $e^{-1},e^{-1}\delta,\gamma$ and $2\pi i$, or equivalently of $e,\delta,\gamma$ and $\pi$. For the two constants in \cref{thm:main}, the factor $e^{-1}$ in \eqref{eq:hardy} already presents a difficulty. The natural Laplace integrals are
\[
 \int_0^\infty e^{-x}\log x\,dx=-\gamma,\qquad
 \int_1^\infty e^{-x}\frac{dx}{x}=e^{-1}\delta .
\]
Multiplying a relation of degree $m_0$ in $\delta$ by $e^{-m_0}$ gives a polynomial in these integrals and $e^{-1}$. In the Laplace transform at~$1$, each factor $e^{-1}$ corresponds to a translation by one.

We use the arithmetic interpolation theorems of OpenAI. We refer to the two papers~\cite{I,II} as \Iref\ and \IIref. The proof in \IIref\ compares solutions of a differential equation on successive turns about the origin. The coefficient of the exponentially growing solution is a polynomial in the winding number. Under the hypothesis that $\gamma$ is algebraic, the normalization in \IIref, Theorem~9.5, reduces the comparison to interpolation at integers. For a relation between $\gamma$ and $\delta$ we use instead the unconditional comparison of \IIref, Theorem~9.4, with
\begin{equation}\label{eq:H}
 H(u)=\frac{e^{-\gamma u}}{\Gamma(1+u)}.
\end{equation}
Indeed, integration of $x^uH(u)$ against $e^{-x}\,dx$ gives $e^{-\gamma u}$. Convolution supplies the products with the second integral, and an indeterminate $Z$ records the translations.

A relation between $\gamma$ and $\delta$ would allow us to cancel the growing exponential on prescribed turns. Interpolation in the winding number extracts a polynomial $g(Z)$, which need not be constant. For example, a relation $\delta-a\gamma+c=0$ introduces the factor $1+aZ$. The solutions for the arithmetic comparison are indexed by multiples of a power $g^\eta$. A path passing between the starting points of the integrals can destroy this divisibility.

The order of the starting points determines the change of basis across a real gap. The rows indexed by points to its left are those of the identity, and the rows indexed by points to its right are those of a full turn. On an interior gap we can represent the same residue modulo $g^\eta$ by two polynomials with all their starting points on opposite sides of the gap. Taking their difference reduces the recovery of divisibility to a finite difference in one variable. To make this argument work for a moving point, we compare the Green function of the whole interval with those of the short intervals supporting the individual multiples of $g^\eta$. The difference in their normal derivatives allows us to use both determinations in one harmonic comparison.

\Cref{sec:integrals,sec:interpolation} establish the continuation and interpolation formulas. In \cref{sec:arithmetic} we compare the solutions at infinity, where all the translated systems have the same regular singular part. \Cref{sec:green,sec:path} give the harmonic comparison between successive circles. Iteration gives the exponential solution with bounds excluded by \IIref,~\S11.

The public repository \url{https://github.com/FireflySentinel/euler-gompertz-lean} contains a Lean formalization of the proof.

\section{Translated convolution integrals}\label{sec:integrals}

For $s>0$ put $\mathsf u(s)=-\gamma-\log s$. By \eqref{eq:hardy} and differentiation, the exponential integral satisfies
\begin{equation}\label{eq:e1}
 E_1(s)=\int_1^\infty e^{-st}\frac{dt}{t}
      =\mathsf u(s)+\Ein(s),\qquad
 \Ein(s)=\sum_{n\ge1}\frac{(-1)^{n-1}s^n}{n\,n!}.
\end{equation}
In particular, $E_1(1)=e^{-1}\delta$ and $\mathsf u(1)=-\gamma$. We shall realize products of $\mathsf u(s),E_1(s)$ and $e^{-s}$ as Laplace transforms. The lower endpoint of each inverse transform will determine the monodromy of an additional integral.

Put $K(x)=\one_{[1,\infty)}(x)/x$ and, for nonnegative integers $i,j$, set
\[
 A_{i0}(x)=i![u^i]x^u H(u)\quad(x>0),\qquad
 A_{ij}=A_{i0}*K^{*j}\quad(j\ge1).
\]
We extend $A_{i0}$ by zero to the negative half-line. For $i=0$ these are the Dickman integrals of Soundararajan~\cite{Sound}, or $j!K_j(x,0)$ in the notation of Franze~\cite[(2)]{Franze}. With $H$ as in \eqref{eq:H}, Soundararajan's Dickman constants $C_j$ satisfy $\sum_{j\ge0}C_j(-u)^j=H(u)$~\cite[Proposition~1]{Sound}. Here $H$ will occur in an exact fundamental matrix at infinity.

The support of $A_{ij}$ starts at $j$. For $t>0$, the substitution $t_\nu=1+t w_\nu$ in the convolution at $x=j+t$ gives
\begin{equation}\label{eq:simplex}
 A_{ij}(j+t)=t^j\int_{\substack{w_\nu\ge0\\ \sum w_\nu\le1}}
 A_{i0}\bigl(t(1-\textstyle\sum w_\nu)\bigr)
 \prod_{\nu=1}^{j}\frac{dw_\nu}{1+t w_\nu}.
\end{equation}
Thus the function is real analytic to the right of $j$ and is $O(t^j(1+|\log t|)^i)$ as $t\downarrow0$. With $\mathfrak L$ denoting the one-sided Laplace transform, the Gamma integral and the convolution theorem give
\begin{equation}\label{eq:laplace}
 s\mathfrak L\big(A_{ij}(\,\cdot-a)\big)(s)
    =e^{-as}\mathsf u(s)^i E_1(s)^j\qquad (a\in\Z_{\ge0}).
\end{equation}

Let $\beta=2\pi i$. To record weights and translations we use the polynomial ring $\Q[U,V,Z,B]$ with the automorphism and evaluations
\begin{equation}\label{eq:turn}
 \ts F=F(U+B,V+B,Z,B),\qquad
 a_k(F)=F(-\gamma+k\beta,e^{-1}\delta+k\beta,e^{-1},\beta)
 \quad(k\in\Z).
\end{equation}
For integers $a\ge0$ and $0\le d\le N$, the block of translation $a$, weight $N$ and degree bound $d$ has basis
\[
 e_{ij}^{a,N}=Z^a U^i V^j B^{N-i-j},\qquad i,j\ge0,\quad i+j\le d.
\]
The degree of a basis vector will always mean $i+j$. We take finite direct sums with distinct pairs $(a,N)$ and omit the superscripts within a block. The factor $B^{N-i-j}$ makes each block invariant under $\ts$. On this space put
\[
 D_1=B\partial_U,\quad D_2=B\partial_V,\quad D=D_1+D_2,\quad
 J e_{ij}=(a+j)e_{ij},\quad \Bet e_{ij}=\beta^{N-i-j}e_{ij}.
\]
In particular $\ts=\exp D$. Let $\pi_0$ add the $e_{00}$ coordinates of all blocks.

We adjoin to the convolution system a single equation whose homogeneous solution is the exponential. The resulting connection is
\begin{equation}\label{eq:system}
 \cE\colon\quad (x\Id-J)y'=Dy,\qquad w'=w+\pi_0y .
\end{equation}
For $F=e_{ij}^{a,N}$ and $x>a+j$, define $Y_F=(y_F,w_F)$ by
\begin{align}
 (y_F)_{r,t}(x)&=\beta^{N-i-j}\binom ir\binom jt
       A_{i-r,j-t}(x-a-t) \qquad (0\le r\le i,\ 0\le t\le j),\label{eq:rows}\\
 w_F(x)&=e^x\int_{a+j}^x e^{-t}\pi_0y_F(t)\,dt .\label{eq:last}
\end{align}
All other entries of $y_F$ are zero. We extend linearly in $F$ on a common right ray. In the terminology of \IIref, \S10.2, $Y_F$ is the compact lift. The lower limit in \eqref{eq:last} depends on the column, even within one block. We write $E(x)=(0,e^x)$.

\begin{lemma}\label[lemma]{lem:compact}
The columns $Y_F$ for the monomial basis, together with $E$, form a fundamental matrix of \eqref{eq:system} on the common ray, and
\[
 \lim_{x\to+\infty} e^{-x}w_F(x)=a_0(F).
\]
\end{lemma}
\begin{proof}
Let $Y_{\reg}$ be the matrix of the $y_F$, with each column extended by zero to the left of its starting point. By \eqref{eq:laplace},
\begin{equation}\label{eq:matrixlap}
 s\mathfrak L Y_{\reg}
 =e^{-sJ}\exp\big(\mathsf u(s)D_1+E_1(s)D_2\big)\Bet .
\end{equation}
Since $[J,D_1]=0$, $[J,D_2]=-D_2$ and $E_1'(s)=-e^{-s}/s$, differentiation gives
\[
 -(\partial_s+J)(s\mathfrak L Y_{\reg})=D\mathfrak L Y_{\reg}.
\]
This is the first equation in \eqref{eq:system} after Laplace transformation, with the extensions by zero differentiated distributionally. On the common ray $Y_{\reg}$ is triangular with diagonal $\Bet$. The second equation follows from \eqref{eq:last}, and the limit is \eqref{eq:laplace} at $s=1$.
\end{proof}

\subsection{The fundamental matrix at infinity}\label{sec:infinity}

To compute the effect of a full turn we separate the logarithms in \eqref{eq:matrixlap} from the entire factor
\[
 \Phi(s)=e^{-sJ}\exp\big(\Ein(s)D_2\big)=\sum_{n\ge0}\Phi_n s^n .
\]
Write $\fall Dn=\prod_{\ell=0}^{n-1}(D-\ell\Id)$, with $\fall D0=\Id$. The two sequences
\begin{equation}\label{eq:coeff}
 G_n=\Phi_n\fall Dn,\qquad
 S_n=\left(\sum_{\ell=0}^n\Phi_\ell\right)\fall Dn
\end{equation}
will give the expansions of the regular part and of the last row, respectively. For uniform estimates, let $M\ge2$ be an integer bounding the rank, weights and diagonal entries of $J$. We use the maximum row sum norm and write $\poly$ for a polynomial bound with absolute exponents.

\begin{lemma}\label[lemma]{lem:infinity}
The series $G(z)=\sum_{n\ge0}G_n z^n$ converges for $|z|<1/(CM)$ with an absolute $C$, and on the branch from the positive ray
\begin{equation}\label{eq:frame}
 Y_{\reg}(x)=G(1/x)x^D H(D)\Bet \qquad (x>CM).
\end{equation}
Both $G_n$ and $S_n$ have denominators dividing $(n!)^2$, independently of the size of the blocks. For $n\ge1$ they satisfy
\begin{align}
 G_n(D-n\Id)-DG_n&=JG_{n-1}(D-(n-1)\Id),\label{eq:grec}\\
 S_n&=S_{n-1}(D-(n-1)\Id)+G_n .\label{eq:srec}
\end{align}
\end{lemma}
\begin{proof}
Using \eqref{eq:e1}, the commutator relations give $s\Phi'=-sJ\Phi+\Phi D-D\Phi$. Comparing coefficients and multiplying on the right by $\fall D{n-1}$ gives \eqref{eq:grec}. The second recurrence follows from \eqref{eq:coeff}.

Nilpotence of $D_2$ and $|\Ein(s)|\le e^{|s|}$ give $\|\Phi(s)\|\le \exp(\poly(M)+CM|s|)$. Cauchy's estimate on the circle of radius $n/(CM)$ and $\|\fall Dn\|\le n!2^{n+O(M)}$ yield, after increasing $C$,
\begin{equation}\label{eq:bounds}
 \|\Phi_n\|\le e^{\poly(M)}\frac{(CM)^n}{n!},\quad
 \|G_n\|\le e^{\poly(M)}(CM)^n,\quad
 \|S_n\|\le e^{\poly(M)}C^n n!.
\end{equation}
By \eqref{eq:grec}, $G(1/x)x^D$ solves the first equation of \eqref{eq:system}. Since $G_0=\Id$, we can write $Y_{\reg}(x)=G(1/x)x^D C_\infty$ near infinity. In $s\mathfrak L Y_{\reg}$ the integral over a bounded interval is $o(1)$ as $s\downarrow0$. Replacing $G(1/x)$ by $\Id$ on the remaining ray also costs $o(1)$, since for a fixed system the difference in the integrand before multiplication by $e^{-sx}$ is $O((1+\log x)^M/x)$. Thus \eqref{eq:matrixlap} gives
\[
 s^{-D}\Gamma(1+D)C_\infty=e^{(-\gamma-\log s)D}\Bet+o(1).
\]
The two polynomials in $\log s$ agree, proving \eqref{eq:frame}.

For the integrality assertion, $D_2^j/j!$ has integer entries. In a term of degree $n$ of $e^{-sJ}\Ein(s)^j$ the product of the factorial denominators divides $n!$ by the multinomial formula. The remaining divisors from $\Ein$ divide the product of those factorials. This proves the assertion for $\Phi_n$ and hence for both matrices in \eqref{eq:coeff}.
\end{proof}

\subsection{Continuation across the real axis}

Let $P_r$ be the coordinate projection onto the monomials starting at $r$, that is, with $a+j=r$, and let $P_{>r}=\sum_{b>r}P_b$. Superscripts $+$ and $-$ refer to continuation from the right ray through the upper and lower half-planes.

\begin{proposition}\label[proposition]{prop:cut}
For $r\in\Z$ and $x\in(r,r+1)$,
\begin{equation}\label{eq:cut}
 Y_F^+(x)=Y_{C_rF}^-(x),\qquad C_r=\Id+P_{>r}(\ts-\Id).
\end{equation}
A positive turn enclosing all the finite singularities takes $Y_F$ to $Y_{\ts F}$. The coefficient of $E$ on the positive ray after $k$ turns is $a_k(F)$.
\end{proposition}
\begin{proof}
We first show why continuation around $r$ can change only rows indexed by $P_r$ in the matrix relating the two bases of solutions. At $x=r$ the residue $R_r$ of \eqref{eq:system} has regular block $P_rD$ and zero last row and column. It is nilpotent. With $t=x-r$ a local fundamental matrix is $L(t)t^{R_r}$, where $L$ is holomorphic and $L(0)=\Id$. This is the nonresonant regular singular normal form. Equivalently, \IIref, Lemma~6.18, applies to the equation for $L$, whose residue $\operatorname{ad}R_r$ is nilpotent and kills the initial value $\Id$.

In these coordinates the image of local monodromy minus the identity lies in $\operatorname{im}P_r$, extended by zero in the last coordinate. Indeed, $\operatorname{im}(e^{\beta R_r}-\Id)\subseteq\operatorname{im}R_r$. The columns starting at $r$ span precisely this coordinate space of local constants. For such a column every nonzero regular entry outside $P_r$ has second index $t'<j$ and is $O(t^{j-t'}(1+|\log t|)^i)$ by \eqref{eq:simplex}. The last entry tends to zero by \eqref{eq:last}. Since $L(t)-\Id=O(t)$ and $t^{R_r}-\Id$ has image in $\operatorname{im}P_r$, the entries of $L(t)t^{R_r}c$ outside $P_r$ tend to those of $c$. The starting columns therefore have their constants in $\operatorname{im}P_r$, and their independence and number give equality. Their upper and lower determinations agree to the right of $r$ by \eqref{eq:rows} and \eqref{eq:last}.

Now include $E$ in both bases and let $M_r$ express the upper basis in the lower one on $(r,r+1)$. The upper semicircle about $r$ followed by the reverse lower semicircle is a positive circuit. If $N_r$ denotes its matrix in the lower basis to the right of $r$, then
\[
 M_{r-1}=N_rM_r,\qquad \operatorname{im}(N_r-\Id)\subseteq\operatorname{im}P_r.
\]
As we move from right to left, each regular row changes at most once. The last row never changes, so the continuation introduces no extra multiple of $E$. On the far left the regular change is the full turn, which by \eqref{eq:frame} is
\[
 (H(D)\Bet)^{-1} e^{\beta D} H(D)\Bet=\exp D=\ts ,
\]
since $\Bet^{-1}\beta D\Bet=D$. This determines every row on each gap and proves \eqref{eq:cut}. The last assertion follows from \cref{lem:compact} and $a_0\ts^k=a_k$.
\end{proof}

\section{Interpolation and continuation across a gap}\label{sec:interpolation}

Suppose that $0\ne P\in\Q[X_1,X_2]$ satisfies $P(\gamma,\delta)=0$. Write $d_0=\deg P\ge1$, $m_0=\deg_{X_2} P$ and $P_{d_0}$ for the homogeneous part of degree $d_0$. Consider the polynomial in $t$
\begin{equation}\label{eq:R}
 \mathcal R(t)=Z^{m_0}P\bigl(-U+tB,(V-tB)/Z\bigr).
\end{equation}
By \eqref{eq:turn}, $a_k(\mathcal R(k))=0$. The coefficient of $t^{d_0}$ is
\begin{equation}\label{eq:leading}
 B^{d_0} Z^{m_0}P_{d_0}(1,-1/Z)=B^{d_0}Z^\nu g(Z),\qquad g(0)\ne0,
\end{equation}
where $\nu\ge0$ and $g\in\Q[Z]$. Indeed, distinct monomials of $P_{d_0}$ give distinct powers of $Z$. Both $d_0$ and $g$ are fixed from now on.

We need a sum in which each summand cancels the growing exponential on almost all turns, with a bound on the number of exceptions independent of the length of the interpolation interval.

\begin{lemma}\label[lemma]{lem:split}
Let $\cI$ be an interval of $n>d_0$ consecutive integers and $m'=n-d_0$. Then
\begin{equation}\label{eq:split}
 (B^{d_0}Z^\nu g)^{m'}
   =\sum_{\substack{S\subset\cI\\|S|=d_0}}
       c_S\prod_{k\in\cI\setminus S} \mathcal R(k),
 \qquad
 c_S=\prod_{\substack{k\in\cI\setminus S\\j\in S}}(k-j)^{-1}.
\end{equation}
The rational multipliers have bit size $O(d_0m'\log n)$. The summand indexed by $S$ is in $\ker a_k$ for every $k\in\cI\setminus S$.
\end{lemma}
\begin{proof}
This is the leading coefficient in Sylvester's double sum formula~\cite[Main Theorem, case $m=d<n$]{Sylvester}. In that formula take the first polynomial to be $f(t)=\mathcal R(t)/[t^{d_0}]\mathcal R(t)$, the second to be $\prod_{k\in\cI}(t-k)$ and the indices to be $(0,d_0)$. The sum equals $f(t)$. Its coefficient of $t^{d_0}$ is $\sum_S c_S\prod_{k\notin S} f(k)$, where $k$ ranges over $\cI$. Reversing the order of the differences in both products contributes the same sign $(-1)^{d_0m'}$ to numerator and denominator. This specialization is valid also for repeated roots of $f$, since only differences between distinct nodes of $\cI$ occur in the denominators. Clearing the leading coefficient gives \eqref{eq:split}. The remaining assertions follow from $1\le |k-j|<n$ in the product and the multiplicativity of $a_k$.
\end{proof}

For example, $P(X_1,X_2)=X_2-aX_1+c$ gives $\mathcal R(t)=V+aZU+cZ-tB(1+aZ)$. If $a\ne0$, the leading coefficient introduces a nonconstant factor. Even a single crossing can remove it, since
\[
 C_0\big((1+aZ)U\big)=(1+aZ)U+aZB.
\]
We next prove that, after allowing a range of translations, the two determinations of the divisible polynomials together recover the needed space.

Fix nonnegative integer intervals $[a_-,a_+]$ and $[N_-,N_+]$ and an integer $1\le d\le N_-$. Let $\cM$ be the monomial basis of the sum of the corresponding blocks. For an integer $\eta\ge0$ write $\mu=\eta\deg g$ and assume $\mu\le a_+-a_-$. For $a_-\le\ell\le a_+-\mu$ put
\begin{equation}\label{eq:local}
 \cL_{\eta,\ell}
  =\Span_{\Q}\{Z^\ell g^\eta U^i V^j B^{N-i-j}:
        i+j\le d,\ N_-\le N\le N_+\},\qquad
 \cL_\eta=\sum_\ell\cL_{\eta,\ell}.
\end{equation}
Since $g(0)\ne0$, $\cL_\eta$ consists of all multiples of $g^\eta$ in the span of $\cM$. We shall use the space
\begin{equation}\label{eq:V}
 \cV_\eta=\cL_\eta+\Span_\Q\{F\in\cM:\deg_{U,V}F<d\}.
\end{equation}
Thus divisibility is imposed only in degree $d$. The starting points for the full system and for $\cL_{\eta,\ell}$ lie, respectively, in
\begin{equation}\label{eq:intervals}
 I=[a_-,a_++d],\qquad I_\ell=[\ell,\ell+\mu+d].
\end{equation}

\begin{proposition}\label[proposition]{prop:gap}
Let $C=C_r$ or $C_r^{-1}$ on the gap $(r,r+1)$. Then $C\cV_\eta=\cV_\eta$, and $C$ preserves $\cL_{\eta,\ell}$ whenever the gap misses $I_\ell$. If the gap lies in $I$ at distance greater than $\mu+d+1$ from both endpoints, then
\begin{equation}\label{eq:span}
 \cV_\eta=\cL_\eta+C^{-1}\cL_\eta .
\end{equation}
The coefficients in these spanning relations can be taken rational of bit size polynomial in $M+\eta$ for fixed $g$.
\end{proposition}

\begin{figure}[htbp]
\centering
\includegraphics[width=.94\linewidth]{figures/cuts.pdf}
\caption{Continuation from $x_0$ to a gap, with $\mu=4$ and $d=3$. The brackets give the exponents of $Z$ in two representatives of the same residue. The shaded intervals include all their starting points $a+j$. Only the second interval is enclosed by the upper path followed by the reverse lower path.}
\label{fig:cuts}
\end{figure}

\begin{proof}
The operator $C-\Id$ lowers degree in $U,V$ and preserves weight and translation by \eqref{eq:cut}. This proves the assertion for $\cV_\eta$. On a block of starting points entirely to the left of the gap $C$ is the identity, and on one entirely to the right it is $\ts^\epsilon$, with $\epsilon=1$ or $-1$. This proves the assertion for $I_\ell$ disjoint from the gap.

\Needspace{8\baselineskip}
For \eqref{eq:span} the case $\mu=0$ is immediate. Otherwise, fix a weight $N$ and work modulo $g^\eta$ in the variable $Z$. Any $\mu$ consecutive powers of $Z$ form a basis of the quotient since $Z$ is a unit there. Thus each residue $A$ has two representatives $A_-$ and $A_+$, using the first and last $\mu$ powers in $[a_-,a_+]$. By the distance hypothesis all starting points of $A_-$ are to the left of the gap and all those of $A_+$ are to its right, as in \cref{fig:cuts}. Consequently
\[
 A_- - A_+\in\cL_\eta,\qquad
 C(A_- - A_+)\equiv(\Id-\ts^\epsilon)A\pmod{g^\eta}.
\]
For $F\in\cV_\eta$ the residue of $CF$ has degree at most $d-1$. It is therefore $(\Id-\ts^\epsilon)A$ for some residue of degree at most $d$. Indeed, after factoring out $B^N$, the variables $U/B$ and $(V-U)/B$ identify $\ts^\epsilon$ with translation by $\epsilon$ in the first variable. The finite difference of its $j$th power has leading term $-\epsilon j(U/B)^{j-1}$ for the operator $\Id-\ts^\epsilon$. Taking a discrete primitive costs one degree, and $N\ge d$ clears the powers of $B$.

It follows that $C(F-A_-+A_+)\in\cL_\eta$. This gives one inclusion in \eqref{eq:span}, and the other follows from invariance. The matrices in \eqref{eq:cut} and \eqref{eq:local} have polynomial dimensions and bit bounds. The same bounds for changes of basis and spanning expressions follow from the determinant bound after clearing denominators.
\end{proof}

\section{Arithmetic comparison at infinity}\label{sec:arithmetic}

The two lifts that we compare differ by $a_k(F)E(x)$ on the $k$th turn. Near the finite singularities we need the lower limits in \eqref{eq:last}. On a large circle we must subtract the growing exponential before making an arithmetic comparison. We first describe the bounds required of that comparison.

\subsection{The obstruction for the exponential}\label{sec:obstruction}

The comparison takes place in the category of flats of \Iref\ and \IIref. The width $h$ specifies the length of the interval of shifts in a coefficient module. On the complex side we prescribe solution values on a small subobject of this module. At the finite place the inverse branches of the logarithm force their cyclotomic translates into the same data.

We use the internal setting of \IIref, \S\S2--4. Write $\Xpar$ for the positive infinite parameter denoted there by $x$, and put
\[
 \Lambda=\log\Xpar,\quad t_j=\exp(\Lambda^j),\quad
 L=\lceil t_{0.5}\rceil,\quad m=\lceil t_{0.86}\rceil,\quad
 T=\lceil t_{1.1}\rceil,\quad W=\log T .
\]
In particular $W\sim(\log L)^{2.2}$. Polynomial bounds have standard exponents, and each family in a comparison is internal with uniform bounds. We take the coefficient field and primes of \IIref, \S\S4.2, 4.5 and 11.2, with
\begin{equation}\label{eq:par}
 K_0=\Q(i),\quad p\sim L^3,\quad b=m\Lambda^3/p,\quad
 \ki=\lceil20\log_2 L\rceil,\quad \lambda_i=2^{-i}\quad(0\le i\le\ki).
\end{equation}
We take cyclotomic exponent $7$ in the coefficient field. We pass successively through the complex tuples of \IIref\ with thermal factors $\lambda_i$, then to the places above $p$. At a complex component with factor $\lambda$ the depth of $c$ is $\vdep(c)=-\lambda\log|c|$. A scalar $c$ there is wide if $\log^+|c|\le\poly(\Xpar)$.

For $0<h\le T$ let $B_h$ be the filtered quotient of \IIref, \S4.6, and $Q_h$ the image of the initial lattice from \S4.7 there. Write $\zeta_n$ for a primitive $n$th root of unity and put $\mathfrak g=(m+1)\log 2$ and $b_0=[K_0(\zeta_{l_0}):\Q]b$, where $l_0\sim\Lambda^{100}$. Theorem~4.10 of \IIref\ gives $\sum_{j=0}^{p-2}\zeta_p^jQ_h=B_h$ and
\begin{equation}\label{eq:length}
 \len B_h=h\mathfrak g,\qquad
 \mathfrak g/b\asymp p/\Lambda^3,\qquad
 \len Q_h\le hb_0,\qquad b_0/b=O(\Lambda^{100}).
\end{equation}
We use length in units of $Tb$ and energy in units of $T^2b$, keeping $\len$ for unnormalized length. A negligible error, denoted by $\negl$, is $O(L^{-c})$ for every standard $c>0$ in these units. This is the precision called $\mathrm W$ in \IIref. We use the fine precision of \IIref, \S4.2, for persistence, absolute precision for the moments and computation precision for the block multiplications.

For a connection $\mathcal F$ of rank $d'$ the de Rham fiber $D_h(\mathcal F,x)$ is identified in value coordinates with $B_h^{\oplus d'}$ (\IIref, Definition~6.6 and Proposition~6.7). Transfers use the quotient presentation on moments of multiplicity $m$. A datum $\mathcal D$ at a site is a flat subobject of this quotient, represented by a lattice between its denominator and numerator. A solution column $Y_j$ with wide entries gives a map from $B_h$ to the fiber. For a list of such columns and fractions $s_j\ge0$ we use the request of \IIref, \S6.4, and its cost of inclusion in $\mathcal D$,
\begin{equation}\label{eq:cost}
 \cS_h(Y,s)=\sum_j Y_j\,\tau^{h s_j}Q_h,\qquad
 \cost(\cS,\mathcal D)=\frac{\len((\cS+\mathcal D)/\mathcal D)}{Tb}.
\end{equation}
Here $\tau^u Q_h$ is the image of the shift by $u$ in $B_h$. These images decrease with $u$ and vanish for $u\ge h$. Projection to width $h'\le h$ takes $Q_h$ onto $Q_{h'}$, and the shifted inclusion in the other direction has image $\tau^{h-h'}Q_h$ on $Q_{h'}$ (\IIref, \S\S4.7 and 6.4).

Length and cost bounds use the sampling convention of \IIref, \S7.3. The site in a component can have any internally finite conditional distribution, with the same representatives for all choices. An inequality in mean allows a negligible expected positive part of the excess. The worst mean takes the maximum over choices of one site per component, independent of the averaging index of \IIref, \S7.3. In an arithmetic transfer each target sample uses the full source distribution.

The mesh energy of \Iref, \S3, measures the enlargement of the output lattices needed for the Cauchy matrix taking principal parts at the holes to regular coefficients. We use its average over components and at the midpoints of the intervals of \IIref, \S7.4. More precisely, the parameter of the lattice representatives ranges over $(0,1)$. For standard $0.6\le\xi\le0.8$ the subintervals of length $\gtrsim 1/t_\xi$ are called pads of exponent $\xi$ in \IIref, \S7.3. Persistence is required on all such intervals for $\xi=0.6$. The mesoscopic average uses $\lfloor t_{0.59}\rfloor$ equal intervals, with the index chosen uniformly and independently of site sampling.

For the last comparison let $l_1$ be the auxiliary prime of \IIref, \S11.2, and put
\begin{equation}\label{eq:final}
 \begin{aligned}
 A_f&=L(\log L)^{1/20},& \alpha&=\lambda_{\ki}A_f,&
 f&=\ord_{l_1}(p),\\
 n_f&=p^f-1,& r&=n_f\alpha,&
 x_j^{\mathrm f}&=(\zeta_p-1)q_f\xi_f^j\quad(0\le j<n_f).
 \end{aligned}
\end{equation}
Here $|q_f|=e^{-A_f}$ and $\xi_f$ is a primitive $n_f$th root of unity in the prescribed comparison. The common depth $r$ of the meshes satisfies $L^c\le\log r\le\poly(L)$ for some standard $c>0$, since $p<f\le l_1$.

\begin{proposition}[Consequence of {\IIref, \S11}]\label[proposition]{prop:obstruction}
At the last complex tuple, with the sites \eqref{eq:final} and the markings of \IIref, \S11.2, let $h/T=L^{-o(1)}$ and $0<h\le T$. Data of width $h$ at depth $r$ in the fibers of $y'=y$ containing $e^{x_j^{\mathrm f}}Q_h$ with sampling cannot have both energy and worst mean length at most $L^2$ up to negligible error.
\end{proposition}

\begin{proof}
In the proof of \IIref, Proposition~11.1, the preceding construction of the exponential is used only in the paragraph \emph{Image and transfer}, through the hypotheses just stated. For the present $h$, the Taylor order $\lceil10^5h/\alpha\rceil$ is still $T^{1+o(1)}$, and the multiplier there still has depth $o(h)$ at the finite place. Thus the same image and transfer give the data of that proposition. Proposition~11.3 and the final length inequality in \IIref, \S11.6, then give
\[
 L^{3-o(1)}=\frac{h\mathfrak g}{2Tb}\le L^2+o(1),
\]
a contradiction.
\end{proof}

\subsection{Transfers and changes of width}\label{sec:fibers}

We recall the rules of \IIref\ in the form needed below. A transfer carries a map if it takes its graph to the prescribed graph at the target. For carried inputs and maps the cost \eqref{eq:cost} does not increase in conditional mean (\IIref, Propositions~6.3 and~6.9). In particular we may use
\[
 \cost(\cS,F^{-1}\mathcal D)=\cost(F\cS,\mathcal D),\qquad
 \cost(F\cS,F\mathcal D)\le\cost(\cS,\mathcal D).
\]
By \eqref{eq:length} a request on $k$ columns has length at most $khb_0$. By the inclusion criterion following Proposition~6.9, the request on a column at fraction $s$ is contained in that on a list if the column is a rational linear combination of entries at fractions at most $s$ with coefficients of logarithmic height $o(t_{0.83})$. All lists used together below have polynomial size in $L$, with rational changes of spanning list of polynomial bit size in $L$.

For a wide scalar $c$, \IIref, Theorem~5.5, gives
\begin{equation}\label{eq:scalar}
 \begin{aligned}
 \vdep(c)\ge500h&\ \Longrightarrow\ c B_h=0,\\
 \vdep(c)\le u,\quad u\ge0&\ \Longrightarrow\
  \ker c\subseteq\tau^{(h-100u)_+}B_h,\qquad \len\ker c\le100u\mathfrak g .
 \end{aligned}
\end{equation}
At marked centers, basic rational functions have carried multiplication (\IIref, Definition~6.4 and Proposition~6.5). Their degrees are polynomially bounded in $\Xpar$, their coefficients have carried action, and their denominators are wide units at the centers. Horizontal maps with wide jets act by their values. Marked changes of variables as in \IIref, \S6.4, induce the identity in value coordinates.

The finite punctures of our systems are integers, including $0$, and we include $\infty$. The sites we use satisfy
\[
 \log^+|x|,\ \log^+|x-a|^{-1}\le\poly(L)
\]
for each finite puncture $a$. A mesh is safe in the sense of \IIref, \S7.7, if the corresponding bounds and the absolute pairwise depths are at most $\Xpar^{o(1)}$. Its holes have radii $\exp(-r/\lambda)$, and both the ratio of site count to $r$ and its reciprocal are polynomially bounded in $L$. A free graph is one with persistent representatives of negligible energy. On safe meshes \IIref, Theorem~7.14, supplies free numerators and denominators, the graphs of width projections and shifted inclusions, and the graphs of basic rational horizontal maps, allowing common local wide constants. Images and preimages under such maps use the input once. They preserve the energy bound by \IIref, Lemma~7.5, with clipping and reset in the caps $[0,100T]$, enlarged to $[0,101T]$ for shifted graphs.

We shall use $z=1/x$ as an additional center while the mesh energy is computed in $x$. The proof of \IIref, Theorem~7.14, for affine centers applies to this center as well. In fact the stopped process $1/x$ is a bounded holomorphic martingale on the outer region of \IIref, \S7.7, since $0$ is a puncture and $\log^+|1/x|\le\Xpar^{0.3}$ there. Hence the stopped transfer marks both centers by \IIref, \S\S3.6 and 5.4. If $x,x'$ agree to depth $4t_{10}$ at safe points, their inverses agree to depth at least $4t_{10}-\poly(\Xpar)>500h$. By \eqref{eq:scalar} the identifications on the merger circles in the proof of \IIref, Proposition~7.12, are unchanged. The exit estimate there concerns the same punctures in $x$. Thus the auxiliary mesh argument of Theorem~7.14 gives free graphs for the identification and its inverse. The rational denominators in the two presentations below are wide units throughout this region, since $1-z(a+j)=(x-a-j)/x$.

\subsection{Sectorial solutions}\label{sec:sector}

Write $q=\log x$ on the universal cover of a neighborhood of infinity. We write $Y_F(q)$ for the pullback of the compact column. On the sector $|\Im q-2\pi k|\le\pi+1/10$ the lift with the growing exponential subtracted is
\begin{equation}\label{eq:sector}
 Y_F^{\se}(q)=Y_F(q)-a_k(F)E(x).
\end{equation}
In overlaps we use the nearest central ray, resolving a tie in the same way for all columns. Translation of $q$ by $k\beta$ and of the sector index by $k$ has the effect of applying $\ts^k$ to $F$ on the original sector.

In $z=1/x$ the source and target of the horizontal map sending $x^D H(D)\Bet F$ to $Y_F^{\se}$ are
\begin{equation}\label{eq:systems}
 \cK:\quad z\frac{dy}{dz}=-Dy,\qquad
 \cE_z:\quad z\frac{dy}{dz}=-(\Id-zJ)^{-1}Dy,\quad
 z^2\frac{dw}{dz}=-w-\pi_0y .
\end{equation}
Denote this map by $\mathcal Y^{\se}(z)$. Its upper block is $G(z)$. For the last row, which need not have a convergent expansion at zero, we require an error estimate uniform in both the order and the system.

\begin{lemma}\label[lemma]{lem:sector}
For $|x|\ge CM$ the sectorial columns on the monomial basis have norm at most $\exp(\poly(M+|q|))$ in the indicated sectors. For every integer $1\le n\le |x|/(CM)$,
\begin{equation}\label{eq:gevrey}
 \left\|\mathcal Y^{\se}(z)-\sum_{j=0}^{n-1}
       \col{G_j\\-\pi_0 S_j}z^j\right\|
 \le \exp(\poly(M+|q|))\left(\frac{CMn}{|x|}\right)^n .
\end{equation}
For $|\Im q-2\pi k|\le\pi$ these estimates hold on a disk in $z$ of radius an absolute positive multiple of $|z|$, with the same branch continued throughout.
\end{lemma}
\begin{proof}
Let $\vartheta=\Im q-2\pi k$. On the positive ray of this sheet, \cref{lem:compact,prop:cut} give the last entry of \eqref{eq:sector} as $-\int_0^\infty e^{-t}\pi_0y_F(x+t)\,dt$. We rotate the integration ray through $\phi=\pi/3$ for $\vartheta\ge0$ and through $\phi=-\pi/3$ for $\vartheta\le0$. This gives
\begin{equation}\label{eq:tail}
 w_F^{\se}(x)=-\int_0^{\infty e^{i\phi}}e^{-t}\pi_0 y_F(x+t)\,dt .
\end{equation}
Indeed, rotation at positive $x$ is justified by \eqref{eq:frame} and exponential decay. The right side then continues analytically to the required half of the sector. The angle between $x$ and the ray is at most $2\pi/3+1/10$, so $|x+t|\gg |x|+|t|$ and $\Re t=|t|/2$. Both choices agree in a neighborhood of the positive ray. The same separation holds on slightly smaller relative disks after allowing for the angular margin.

By \eqref{eq:frame} and \eqref{eq:bounds}, the norm of the regular matrix on disks of radius $c(|x|+|t|)$ about $x+t$, for an absolute $c>0$, is bounded by
\[
 \exp(\poly(M+|q|))(1+|t|)^{O(M)} .
\]
Here the finite exponential $(x+t)^D$ uses the logarithm continued along the ray. Integration in \eqref{eq:tail} proves the first bound. After $n$ integrations by parts the last row is
\[
 -\sum_{j<n}\pi_0Y_{\reg}^{(j)}(x)
  -\int_0^{\infty e^{i\phi}}e^{-t}\pi_0Y_{\reg}^{(n)}(x+t)\,dt .
\]
Cauchy's estimate bounds the integral by $\exp(\poly(M+|q|))n!(C/|x|)^n$. The same bound, with a different polynomial, holds after right multiplication by $(x^D H(D)\Bet)^{-1}$, since $H^{-1}$ is analytic near zero.

The $j$th derivative of $\Phi_\ell\fall D\ell x^{-\ell}x^D$ is $\Phi_\ell\fall D{\ell+j}x^{-\ell-j}x^D$. Summing for $\ell+j<n$ gives exactly the coefficients $S_0,\ldots,S_{n-1}$ in \eqref{eq:coeff}. For each $j<n$ the omitted part is the $j$th derivative of the tail starting at $\ell=n-j$. On a relative disk, \eqref{eq:bounds} and Cauchy's estimate bound its contribution after removal of the input matrix by
\[
 e^{\poly(M+|q|)}j!\left(\frac{C}{|x|}\right)^j
                  \left(\frac{CM}{|x|}\right)^{n-j}.
\]
Summation and the geometric bound for the tail of $G$ give \eqref{eq:gevrey}.
\end{proof}

We record also the estimate needed on the inside of the circle.

\begin{lemma}\label[lemma]{lem:compact-bound}
On either half-plane determination, for $|x|\le R_0$ and distance at least $e^{-b_1}$ from the finite singularities, the compact columns on the monomial basis have norm at most
\[
 \exp\big(R_0+\poly(M+b_1+\log R_0)\big)\qquad (R_0,b_1\ge1).
\]
This holds also on continuation a sufficiently small fixed fraction of the distance to the nearest singularity, with the bounds taken on the enlarged region.
\end{lemma}
\begin{proof}
For $|x|\ge CM$ this follows from \eqref{eq:sector} and \cref{lem:sector}. Inside this circle one can continue from $2CM$ on horizontal and vertical segments at height $\pm 3CM$, followed by a vertical segment to $x$. The integral of $|dx|/|x-a|$ for each pole $a$ is $O(1+b_1+\log M)$ on this path. The linear system bound for \eqref{eq:system} proves the claim, including a final segment in the stated disk.
\end{proof}

For general $F$ both column bounds acquire the factor given by the sum of the absolute values of its coefficients. On other exterior sheets one applies $\ts^k$, whose entries have logarithmic size polynomial in $M+\log(2+|k|)$.

\subsection{Comparison on two circles}\label{sec:circles}

We now specify the cost that can be preserved in passing from $\lambda=\lambda_i$ to $\lambda'=\lambda/2$ for $i<\ki$. We take
\begin{equation}\label{eq:scale}
 A=W(\log W)^{1/20},\qquad A'=2A+12/L,\qquad
 \rho=(\log W)^{-1/100}.
\end{equation}
The estimate $W/A=o(\rho)$ allows us to absorb the denominator $(n!)^2$ in \cref{lem:infinity} by reducing the width from $h$ to $(1-\rho)h$. Here and below $T/h$ is polynomially bounded in $L$, and $M,\eta$ are polynomially bounded in $W$.

In the notation of \IIref, \S8.5, a variable of setting $(a,b')$ has depths
\[
 \lambda a,\qquad \lambda(a+b'),\qquad \lambda(a+b')+\lambda'b'
\]
at the source, root and target, respectively, since $[K_0:\Q]=2$. The omitted and comparison disks at infinity have radius $e^{-b'}$, and the omitted disks at finite places have radius one. With $\chi_i$ of setting $(A,4/L)$ and $\xi_i$ a primitive $n_i$th root of unity, put
\begin{equation}\label{eq:arcs}
 n_i=L\left\lceil\frac{r}{L\lambda}\right\rceil+1,\qquad
 z_j=\chi_i\xi_i^j,\qquad x_j=z_j^{-1}\quad(0\le j<n_i).
\end{equation}
The values of $\log|x_j|$ at the two ends are $A$ and $A'$. The mesh depth at both ends is $r$ of \eqref{eq:final}.

\begin{proposition}\label[proposition]{prop:arith}
One may choose the comparisons \eqref{eq:arcs} simultaneously with the final comparison of \cref{prop:obstruction} as follows. For data of width $h$ on the source circle in the fibers of $\cE$, there are data of width $(1-\rho)h$ on the target circle for which energy, worst mean length and worst mean cost of the request
\begin{equation}\label{eq:secrequest}
 \sum_F Y_F^{\se}Q_h,\qquad
 F\ \text{running through the generators in \eqref{eq:local}},
\end{equation}
do not increase, up to negligible error. At the target the request is taken at the reduced width.
\end{proposition}

\begin{proof}
We arrange the markings, carry the input to the map $\mathcal Y^{\se}$, and then carry the map after multiplying by a common scalar. The last step uses the asymptotic estimate only to compare multiplications on distributions. The map of connections is the exact sectorial solution.

\smallskip\noindent\emph{The two coordinates.}
For the mesh energy in $x$ choose $g_0$ of setting $(r/\lambda,10\log(2n_i))$ and the same scale $\chi_i^{-1} n_i g_0$ at each site. The entries in the Cauchy tests of \IIref, \S8.5, depend on ratios
\[
 \frac{\chi_i^{-1} n_i g_0}{x_j-x_k}
     =\frac{n_i g_0}{\xi_i^{-j}-\xi_i^{-k}}\qquad(j\ne k).
\]
These are polynomial in the parameters. The coefficient of $g_0$ is integral by $\prod_{a=1}^{n_i-1}(1-\xi_i^a)=n_i$ and is $O(n_i^2)$ in every complex embedding. Hence the ratios have modulus at most $1/2$ on the required archimedean disks. The pairwise depths are bounded in absolute value by $\poly(L)$ and the scales have depth $r+O(\poly(L))$ at the evaluations and the root, since $\log n_i\le\poly(L)$. Thus the energy comparison with error coefficient at most $e^{-r^2}$ and restoration of depth $r$ apply by \IIref, \S\S3.8 and 7.4.

The arithmetic comparison uses $z$. We take the powered markings of \IIref, \S\S5.4 and 6.5, for $z_j,\Scal,2\Scal$, with $\Scal$ of setting $(4,4)$ common to the sites. All three variables have modulus at most one on the test disks and at the evaluations. For the main circle of \IIref, \S8.5, we use
\[
 \omega_j=z_j^L=\chi_i^L(\xi_i^L)^j .
\]
Indeed $L$ is coprime to $n_i$, and $\chi_i^L$ has setting $(LA,4)$ with $L\le LA\le\poly(L)$. Substitution of this power in the main-circle tests, including the moving clusters at $\omega_j$, preserves the required polynomial bounds on the test disks and the three depths. Distinct powers remain distinct at the Gauss evaluation, and the uniform angular measure at the source maps to uniform angular measure. We include these tests for all the apertures of \IIref, \S8.5, together with those of \S\S4.5 and 11.2 there. With the required roots of unity in the field, the lists are finite at each ordinary instance. Proposition~3.8 of \IIref\ therefore gives simultaneous transfers, with site sampling as in \S7.3 there.

\smallskip\noindent\emph{The regular singular equation.}
We claim that the request for the input columns
\begin{equation}\label{eq:kummer}
 z_j^{-D}H(D)\Bet F,\qquad F\ \text{as in \eqref{eq:secrequest}},
\end{equation}
is carried. In one full block a rational basis is
\[
 Z^a\frac{U^t}{t!}(V-U)^jB^{N-t-j},
 \qquad 0\le j\le d,\quad 0\le t\le d-j .
\]
For fixed $j$, identifying the vector of index $t$ with $u^{d-j-t}$ makes $D$ multiplication by $u$ modulo $u^{d-j+1}$. The columns of $H(D)\Bet$ become
\[
 H(u)\beta^{N-d}(\beta u)^k,\qquad 0\le k\le d-j .
\]
They give a calibrated constant in the sense of \IIref, Definition~8.5. In fact, take the preimage of the request of \IIref, Theorem~9.4, modulo $u^{N-j+1}$ under multiplication by $u^{N-d}$ from the shorter space. Both $H$ and its inverse preserve the ideal $(u^{N-d})$, and the powers of $\beta$ are wide units. Thus the first $N-d$ input coordinates of an element in the ideal must vanish, giving exactly the displayed request on taking the preimage. Its length at both ends is $(d-j+1)\len Q_h$. Lemma~8.7 of \IIref\ applies to this preimage and the direct sum. The rational basis changes preserve the requests on the coordinate copies of $Q_h$ by \IIref, \S6.4.

In the coordinate $\omega=z^L$ use $\omega\,dy/d\omega=-(D/L)y$. For the constant frame just obtained the monodromy at zero is $\Bet^{-1}e^{-\beta D/L}\Bet=\exp(-D/L)$, and at $1$ it is trivial. The matrices and their inverses are rational of polynomial bit size. Nilpotence and analyticity of $H^{\pm1}$ at zero give the required wide bounds for the frame and its inverse on the branches of \IIref, Definition~8.1. Corollary~8.9 there carries the request at $\omega_j$. Pullback at the jointly marked centers gives \eqref{eq:kummer} for full blocks by \IIref, Proposition~6.5 and \S6.4. Adjusting the argument of $\omega$ to $L$ times the argument of $z$ costs $O(L)$ turns and preserves the request by the same rational monodromy.

Finally the injection on the input space given by $Z^\ell\mapsto Z^\ell g^\eta$ commutes with $D$ and $\Bet$. Its rational matrix and a left inverse obtained by polynomial division have polynomial bit sizes. This horizontal injection has images of matching lengths, so \IIref, Lemma~8.7, proves the claim.

\smallskip\noindent\emph{Integral coefficients on short intervals.}
Set
\[
 n=\left\lceil\frac{10^5 h}{\lambda A}\right\rceil,\quad c=(n!)^2,\quad
 \mathcal Y_{<n}(z)=\sum_{j<n}\col{G_j\\-\pi_0S_j}z^j .
\]
We have $\log n=W+O(\log L)$, $m=o(n)$ and $\log(Mn)=o(A)$. By \cref{lem:infinity}, $(cG_j,cS_j)$ is integral for $j\le n$ and has bit size $O(n\log n)$ by \eqref{eq:bounds}. For the block polynomial rule of \IIref, Proposition~6.16, these long coefficients must be shared by many powers of $z$.

Partition $[0,n-1]$ into integer intervals $I'$ of length $\lceil T^{0.6}\rceil$, possibly shorter at the end. Write $v_0$ for the entries of $(cG_{j_0},cS_{j_0})$ at the first index $j_0$ of $I'$. For $j\in I'$ the coefficient vector of $c\mathcal Y_{<n}$ is $\Pi_j v_0$ by \eqref{eq:grec} and \eqref{eq:srec}. The matrices $\Pi_j$ have a common denominator $q_{I'}>0$ with
\begin{equation}\label{eq:bits}
 \text{bit size of }q_{I'}\text{ and }q_{I'}\Pi_j
       =O\big((1+|I'|)\poly(M)\log(2n)\big)=T^{0.6+o(1)} .
\end{equation}
Indeed at index $l>0$ the inverse of $X\mapsto XD-DX-lX$ is a finite geometric series with denominator dividing $l^{2M+1}$, since the commutator is nilpotent of index at most $2M+1$. The other steps are integral with bit bounds $\poly(M)\log(2n)$, which gives \eqref{eq:bits} by multiplication within $I'$.

Writing $v_0=q_{I'}u_{I'}+v_{I'}$ by componentwise Euclidean division gives
\[
 \Pi_j v_0=(q_{I'}\Pi_j)u_{I'}+\Pi_j v_{I'} .
\]
The second summand is integral because both the left side and the first summand are integral. It has the short bit bound \eqref{eq:bits}. Each entry is therefore the product of the same row $(u_{I'}^{\mathsf t},1)$ throughout $I'$ with a short integral column depending on $j$. Factoring out $z^{j_0}$ gives the required polynomial form, with the entries assembled by direct sums and projections.

There are $T^{0.4+o(1)}$ intervals, the offsets are at most $T^{1.1}$, and the short degrees and bit sizes are at most $T^{0.61}$. The long bit bound, including $c$, is $O(n\log n)\le T^{1.01}$. Choose
\[
 e_*=\lceil C n\log(2n)\rceil,\qquad \tw=c\Scal^{e_*},
\]
with $C$ large enough to cover twice the sum of the two bit bounds. Then $e_*\le T^{1.1}$, so Proposition~6.16 carries multiplication by $\tw$ and $\tw\mathcal Y_{<n}$ at computation precision.

\smallskip\noindent\emph{Passage to the horizontal map.}
At either end the value $s_0$ of $\Scal$ has modulus at most $e^{-4}$. For $0\le l\le m$ we have
\[
 \left|c\binom{e_*}{l}s_0^{e_*-l}\right|
 \le 2^{3e_*/2}e^{-4(e_*-m)}\le1 .
\]
On relative disks \cref{lem:sector} gives wide bounds for $\mathcal Y^{\se}$ and an error at most $\exp(-(1-o(1))An)$ on replacing it by $\mathcal Y_{<n}$. Cauchy's estimate for the jets costs $O(m(A'+1))=\poly(\Xpar)$ in the logarithm, which is $o(An)$. Hence every mixed coefficient through order $m$ of $\tw(\mathcal Y^{\se}-\mathcal Y_{<n})$ has depth at least $\lambda An/4\ge25000h$. The vanishing rule of \IIref, Theorem~5.5, carries the exact multiplication. Both systems \eqref{eq:systems} have basic rational coefficients at the centers. By the twist principle of \IIref, Proposition~6.17, we obtain carried horizontal maps
\[
 \tw\colon\cE_z\longrightarrow\cE_z^{(e_*)},\qquad
 \tw\mathcal Y^{\se}\colon\cK\longrightarrow\cE_z^{(e_*)},
\]
where the twist adds $e_*\,d\Scal/\Scal$ times the identity. At the target
\[
 \vdep(cs_0^{e_*})=10\lambda e_*-(\lambda/2)\log c
       =O(hW/A)=o(\rho h).
\]

We can now use the image and preimage argument of \IIref, \S10.6, in the proof of Theorem~10.5. Along each $x$ mesh the twist center is constant, so the multiplier has free graph by \cref{sec:fibers}. At the target its kernel is contained in the kernel of projection to width $(1-\rho)h$ by \eqref{eq:scalar}. Finally the image under $\mathcal Y^{\se}$ of the carried request \eqref{eq:kummer} is precisely \eqref{eq:secrequest}. Thus transferring the image of the data under $\tw$, taking the preimage under $\tw$ and projecting to the smaller width gives all three bounds by that argument.
\end{proof}

\section{Harmonic comparison across the real axis}\label{sec:green}

The comparison in \cref{prop:arith} ends on a circle of log radius $A'$. To use it again we must go back to log radius $A$. In this comparison paths from the smaller circle can pass between consecutive singularities. We use \cref{prop:gap} to continue two lists of columns across each such gap. Their shifts will be chosen so that at every point we can recover the prescribed request from the two lists together.

\subsection{The systems on successive circles}\label{sec:ranges}

In \cref{sec:path} we will stop a path after at most $\Jmax$ exterior steps. To include every turn encountered in these steps, take
\begin{equation}\label{eq:turnset}
 \Jmax=\left\lceil W^2(\log W)^{3/5}\right\rceil,\qquad
 \cI=[-\Jmax-10,\Jmax+10]\cap\Z,\qquad M_0=|\cI|-d_0.
\end{equation}
Each application of \eqref{eq:split} uses $M_0$ powers of $g$. To allow for the resulting changes of degree, translation and weight, put
\[
 \theta_i=(\ki-i)(2\Jmax+4),\qquad d_1=(d_0+1)M_0,\qquad
 d_*=(\theta_0+1)d_1,\qquad R=d_*^4 .
\]
For each integer $0\le\theta\le\theta_0$ use the bounds
\begin{equation}\label{eq:range}
 \begin{aligned}
 a_-&=R-\theta d_1,& a_+&=3R+\theta d_1,\\
 N_-&=2d_*-\theta d_1,& N_+&=2d_*,& d&=(\theta+1)d_1 .
 \end{aligned}
\end{equation}
We write $\cE(\theta)$, $\cM(\theta)$ and $\cL_\eta(\theta)$ for the system, monomial basis and space \eqref{eq:local} with these bounds. Increasing $\theta$ gives a horizontal injection, the coordinate inclusion on $y$ and the identity on $w$. By \eqref{eq:rows} and \eqref{eq:last} it preserves each column already present. For $0\le\eta\le\ki M_0$,
\[
 d+\mu\le 2d_*,\qquad N_--d\ge d_1,\qquad
 I\subset (R/2,4R),\qquad \mu=\eta\deg g.
\]
All dimensions, exponents and the bound $M$ are polynomial in $W$.

For $\eta\ge M_0$ and $\theta<\theta_0$, \cref{lem:split} expresses each generator in \eqref{eq:local} as a sum of terms
\begin{equation}\label{eq:terms}
 F_S=c_S Z^{\ell-\nu M_0}g^{\eta-M_0}
       U^iV^j B^{N-i-j-d_0M_0}\prod_{k\in\cI\setminus S}\mathcal R(k),
       \qquad |S|=d_0 .
\end{equation}
Each $F_S$ belongs to $\cL_{\eta-M_0}(\theta+1)$. Indeed $0\le\nu\le m_0$ by \eqref{eq:leading}, and by \eqref{eq:R} the $Z$ support extends by at most $m_0 M_0$ in either direction. The degree in $U,V$ increases by at most $d_0M_0$, the weights lie between $N-d_0M_0$ and $N$, and $N-d\ge d_1>d_0M_0$. There are polynomially many terms in $W$ since $d_0$ is fixed. Their rational coefficients have polynomial bit bounds by \eqref{eq:split}. For each of these terms,
\begin{equation}\label{eq:exception}
 a_k(F_S)=0\quad\text{for }k\in\cI\setminus S.
\end{equation}

\subsection{Shifts on the two determinations}

We recall the local comparison used to pass from one mesh to another. In a complex component, the data on the old mesh determine predictions $\widehat{\mathcal D}(x)$ in the closed exterior of the merger circles, of radius $(1+r^{-100})e^{-r/\lambda}$ about the old sites. At safe points the predictions lie in the fiber and their lengths are harmonic averages of the old lengths. On a new mesh forming a safe union with the old one, prediction followed by deletion of the old mesh does not increase energy up to negligible error (\IIref, Theorem~7.8 and Proposition~7.12).

Consider a Brownian step from $x_0$ stopped in $|x-x_0|\le b'/2$ in the safe exterior, with $x_0,b',1/b'$ wide. Let $Y$ be a matrix of horizontal columns holomorphic with a common wide bound in $|x-x_0|< b'$. For fractions $s_j(x)$ at the endpoint and $s_j^0\ge\E s_j(x)$ at departure, \IIref, Proposition~7.13, gives in mean
\begin{equation}\label{eq:heat}
 \cost\big(\cS_h(Y(x_0),s^0),\widehat{\mathcal D}(x_0)\big)
 \le \E\cost\big(\cS_h(Y(x),s(x)),\widehat{\mathcal D}(x)\big).
\end{equation}
Here the right side uses sufficiently fine finite sampling. On merger circles one can use the old data and column values giving the same actions. The exact sampling following that proposition preserves any finite list of expectations of bounded measurable functions of the step at each ordinary instance.

For the compact lifts the prescribed determination is the upper one in the closed upper half-plane and the lower one below it. By \eqref{eq:V}, a list of generators of $\cV_\eta$ consists of the monomials of degree less than $d$ and the generators of the spaces $\cL_{\eta,\ell}$. We must retain the latter as we approach the exterior circle, while the former can be given shifts large enough to disappear there. Write
\[
 \Xp=W/2,\qquad \sigma=(\log W)^{-3}.
\]
For an interval $J'=[u,v]$ let $\cG_{J'}$ be its Green function with pole at infinity,
\[
 \cG_{J'}(x)=\log\left|\zeta+\sqrt{\zeta^2-1}\right|,
 \qquad \zeta=\frac{2x-u-v}{v-u},
\]
with the branch making the modulus greater than one off $J'$, and value zero on $J'$. We use the intervals $I,I_\ell$ of \eqref{eq:intervals} and assign the fractions
\begin{equation}\label{eq:green}
 \begin{aligned}
 s_*(x)&=\sigma+\frac{2}{\Xp}\cG_I(x)
        &&\text{to monomials of degree less than }d,\\
 s_\ell(x)&=\sigma-\frac{\sigma}{2\Xp}\cG_{I_\ell}(x)
        &&\text{to the generators of }\cL_{\eta,\ell}.
 \end{aligned}
\end{equation}
We cap the fractions at one when forming requests. For $|x|\le e^{\Xp+1}$ we have $0\le s_\ell\le\sigma\le s_*$ since $\cG_{I_\ell}\le\Xp+O(\log R)$. The same formula gives
\begin{equation}\label{eq:ends}
 s_*\le 2\sigma \quad (|x|\le11R),\qquad
 s_*>1\quad (\Xp\le\log|x|\le\Xp+1).
\end{equation}
Indeed $\cG_I=O(1)$ in the first region and $\cG_I=\Xp+O(\log R)$ in the second.

\begin{lemma}\label[lemma]{lem:green}
Suppose the disk of holomorphy in \eqref{eq:heat} lies in $|x|\le e^{\Xp+1}$ and misses the integers $0,\ldots,4R$. If it meets $I$, suppose the gap it meets is at distance greater than $\mu+d+1$ from both ends of $I$. Then \eqref{eq:heat} holds for the compact lifts with the prescribed determinations and fractions \eqref{eq:green}, provided their continuations satisfy the required wide bounds. One may multiply all columns by a common constant and add a common nonnegative fraction to all shifts before capping, provided the bounds hold for the multiplied columns and the added fraction has conditional expectation at most its departure value.
\end{lemma}

\begin{proof}
When the disk misses $I$, all the fractions are harmonic, and changes of determination preserve each of the indicated spans. The difficulty on a gap of $I$ is that $s_*$ alone is subharmonic. We replace the columns assigned this fraction by continuations of columns from the other half-plane.

\begin{figure}[tbp]
\centering
\includegraphics[width=.92\linewidth]{figures/gap.pdf}
\caption{The two continuations when the gap lies in $I_\ell$. The solid arrow starts in the upper half-plane, the dashed arrow in the lower. At right are the first-order profiles of the corresponding fractions along $x=t+iy$. Both profiles bend down at $y=0$ by \eqref{eq:normal}.}
\label{fig:gap}
\end{figure}

Suppose $I_\ell$ contains the gap. We use $s_\ell$ on one side and $s_*$ on the other, as in \cref{fig:gap}. These two functions agree on the gap and together define a superharmonic function in the disk. To see this, write $I=[u,v]$ and $I_\ell=[u',v']$. The normal derivative into either half-plane at $t\in(u,v)$ is $\partial_{\mathrm{in}}\cG_I(t)=((t-u)(v-t))^{-1/2}$. Thus on the gap
\begin{equation}\label{eq:normal}
 \frac{\partial_{\mathrm{in}}\cG_I}{\partial_{\mathrm{in}}\cG_{I_\ell}}
 =\left(\frac{(t-u')(v'-t)}{(t-u)(v-t)}\right)^{1/2}
 \le\left(\frac{|I_\ell|}{|I|}\right)^{1/2}
 \le\frac{\sigma}{4}.
\end{equation}
For the first inequality, the product $(1+(u'-u)/(t-u'))(1+(v-v')/(v'-t))$ is at least $1+(|I|-|I_\ell|)/|I_\ell|$. The second follows from $|I_\ell|\le2d_*$ and $|I|\ge2R=2d_*^4$. The sum of the two inward derivatives of the joined function is therefore nonpositive. This sum is the density of its distributional Laplacian along the gap. For $I_\ell$ missing the gap we simply use $s_\ell$ on both sides.

Take two copies of the generators of $\cL_\eta$, one on each determination, continued throughout the disk. Each uses $s_\ell$ on its own side and the fraction just obtained on the other side. We claim that at every point the request on this single matrix equals the prescribed request. In the coordinates of one side the two copies span $\cL_\eta$ and $C^{-1}\cL_\eta$, and in those of the other side they span $C\cL_\eta$ and $\cL_\eta$. Their sum is $\cV_\eta$ on either side by \cref{prop:gap}. All fractions are at most $s_*$, so this request contains the monomials of lower degree at $s_*$ as well as the prescribed generators at $s_\ell$.

Conversely a column arriving at $s_*$ belongs to $\cV_\eta$, which is generated at fractions at most $s_*$. A column arriving at $s_\ell$ because its interval misses the gap belongs to the same $\cL_{\eta,\ell}$. Both inclusions follow by the rational coefficient bounds in \cref{prop:gap} and the inclusion criterion of \cref{sec:fibers}. They hold also on the real axis. The stopped supermean inequality for each fraction persists on adding the common fraction and capping at one, by concavity. Applying \eqref{eq:heat} to the two copies together proves the lemma.
\end{proof}

Near either end of $I$ we use the constant fraction $\sigma$ on the same generators of $\cV_\eta$. Invariance in \cref{prop:gap} gives the comparison across every gap with this choice. Within $2R^{2/3}$ of either endpoint we have
\begin{equation}\label{eq:boundary}
 |s_*-\sigma|+\max_\ell |s_\ell-\sigma|
       \le C\sigma\log R/\Xp ,
\end{equation}
since $\cG_I=O(R^{-1/6})$ by the square root formula and $\cG_{I_\ell}=O(\log R)$. This bounds the change of fraction in either direction.

\section{Harmonic comparison between successive circles}\label{sec:path}

At thermal factor $\lambda_i$ for $0\le i<\ki$, we use the circle of log radius $A$ in \eqref{eq:arcs} with the sectorial request on
\begin{equation}\label{eq:round}
 \cL_{iM_0}(\theta_i).
\end{equation}
At $\lambda_{\ki}$ we use the sites of \eqref{eq:final} and the single compact column
\begin{equation}\label{eq:fc}
 Y_{F_c},\qquad F_c=Z^{2R}B^{2d_*}\in\cM(0).
\end{equation}
It is single-valued by \cref{prop:cut}. All these requests have zero shift.

\begin{proposition}\label[proposition]{prop:harmonic}
Fix $0\le i<\ki$. At $\lambda=\lambda_{i+1}$ suppose we have data of width $h$ in $\cE(\theta_i)$ on the circle of log radius $A'$ obtained in \cref{prop:arith}, with cost measured for \eqref{eq:round}. There are data of width $(1-\rho)h$ in $\cE(\theta_{i+1})$ on the next circle, with request \eqref{eq:round} for $i+1$ or \eqref{eq:fc} if $i+1=\ki$, for which the energy, worst mean length and worst mean cost do not increase up to negligible error.
\end{proposition}

Prediction proceeds from the old data to the new sites, whereas the paths used to estimate cost run from a new site to an old merger circle. On the exterior part of such a path, interpolation decreases the exponent of $g$ by $M_0$ and leaves at most $d_0$ exceptional turns for each summand. On returning to the finite singularities, we have monomials of lower degree available in a larger system. The comparison of \cref{lem:green} then restores the original exponent before the path next goes out to infinity.

\subsection{Prediction and stopping}

We work in $\cE(\theta_i)$ with finite punctures $\cP=\{0,1,\ldots,4R\}$ and a puncture at infinity. The old and new meshes form a safe union. Indeed, the log radii are $A'$ and either $A$ or $-A_f+O(\log p)$, and on each circle the chord spacing is at least a constant times its radius divided by its site count. All site counts have logarithms polynomially bounded in $L$, and $\lambda n_i/r=1/2+o(1)$.

Write $X=\log|x|$. To use the compact lifts up to $X=\Xs$ we multiply all columns by the same constant $c_*$, where
\begin{equation}\label{eq:switch}
 \Xs=W-W^{3/4},\qquad c_*=\exp\big(-T e^{-W^{3/4}/2}\big).
\end{equation}
This constant is wide, has free graph, and by \eqref{eq:scalar} its kernel on a fiber has length in our units at most
\[
 100\rank(\cE(\theta_i))\,\lambda e^{-W^{3/4}/2}\mathfrak g/b=\negl
\]
since $W^{3/4}/\log L\to\infty$. We multiply the old data by $c_*$ and form the predictions $\widehat{\mathcal D}(x)$ from these images. For $h'=(1-\rho)h$ the new data are the preimages of the predictions under
\begin{equation}\label{eq:preimage}
 D_{h'}(\cE(\theta_{i+1}),x)[\rho h]\lhook\joinrel\longrightarrow
 D_h(\cE(\theta_{i+1}),x)\lhook\joinrel\longrightarrow
 D_h(\cE(\theta_i),x)\xrightarrow{\,c_*\,}D_h(\cE(\theta_i),x),
\end{equation}
with the shift undone and the result clipped and reset. The first map is the shifted inclusion of \cref{sec:obstruction}, the second the inclusion of \cref{sec:ranges}. Both have free graphs. Each operation uses the data once, so the energy bound follows from \cref{sec:fibers} and the prediction theorem. The kernel estimate and harmonic averaging give the length bound.

By the preimage identity, the remaining cost is that of the new columns multiplied by $c_*$ at fraction $\rho$ against $\widehat{\mathcal D}(x)$. At the old sites, multiplying both columns and data by $c_*$ can only decrease cost. We compare these two requests by successive applications of \eqref{eq:heat}.

Starting at a new site, we take Brownian steps from $x_0$ to the boundary of the disk of radius
\[
 r_{\mathrm{d}}(x_0)=\operatorname{dist}(x_0,\cP)/200.
\]
We stop earlier upon reaching a merger circle, $X=\Xm$ or $|x-a|=e^{-L^4}$ for $a\in\cP$, where
\[
 \Xm=W(\log W)^{1/5}.
\]
A merger takes priority and is the only successful stop. The disks of radius $2r_{\mathrm{d}}(x_0)$ used in \eqref{eq:heat} have wide radii and inverse radii. For every $a\in\cP$ the continuous logarithm of $x-a$ changes by less than $0.006$ in the step and less than $0.011$ in the larger disk.

A path from $X=A$ starts in the exterior, and one from the final sites starts in the interior. At step endpoints we change from the exterior to the interior when $|x|\le10R$, and back when $X\ge\Xp$. We stop after $\Jmax$ exterior steps in total or after $\lceil L^{12}\rceil$ steps of all kinds. On each exterior part we follow $q=\log x$ continuously from an initial argument in $[-\pi,\pi]$. By \eqref{eq:turnset} all sector indices, even on the larger disks, lie in~$\cI$.

During an interior part the range \eqref{eq:range} is fixed. At either endpoint $a$ of $I$ we change from \eqref{eq:green} to the common fraction $\sigma$ when $|x-a|\le R^{1/3}$ and back when $|x-a|\ge R^{2/3}$. Both changes occur within $2R^{2/3}$ of $a$. While \eqref{eq:green} is in use any gap met in a disk of radius $2r_{\mathrm{d}}(x_0)$ is at distance at least $0.99R^{1/3}-1$ from the endpoints if it lies in $I$. This exceeds $\mu+d+1$ by \eqref{eq:range}, so \cref{lem:green} applies.

\begin{lemma}\label[lemma]{lem:stops}
The probability of failure is $o(\rho)$ uniformly in the new site. The expected number of interior parts is $O(\Xm/W)$. Conditional on the start of each such part, its expected number of changes between the two choices of fractions is $O(W/\log R)$.
\end{lemma}

\begin{proof}
For the old sites $x_j$ the logarithmic potential
\[
 V_0(x)=\frac1{n_i}\sum_j\log|x-x_j|
       =\frac1{n_i}\log|x^{n_i}-\chi_i^{-n_i}|
\]
is harmonic up to the stopped boundaries. The product estimate on merger circles in \IIref, \S10.5, applied after scaling by $e^{-A'}$, gives $V_0\ge A'-O(1)$ there, since $r/(\lambda n_i)=O(1)$. On $X=\Xm$ its value is $\Xm+o(1)$ and at the start it is $A'+O(1)$. The minimum principle and optional stopping give probability $O(1/(\Xm-A'))$ of reaching the outer circle. For each $a\in\cP$ the nonnegative harmonic function $\Xm+1-\log|x-a|$ bounds the probability of reaching its small circle by $O((\Xm+A_f+\log p+1)/L^4)$. Summing over $\cP$ gives $o(\rho)$ since $R$ is polynomial in $W$.

We use the disk exit estimate of \IIref, \S10.5, with relative radius $r_{\mathrm{d}}(x)/|x-a|$ in the coordinate $x-a$. The increment of $\log|x-a|$ has conditional mean zero and second moment at least
\[
 \frac12\left(\frac{r_{\mathrm{d}}(x)}{|x-a|}\right)^2
       -\Pr(\text{early stop in the step}\mid x).
\]
For a nearest puncture the ratio is $1/200$. The other squared logarithms have nonnegative expected increments, and early termination occurs at most once. Summing the increments of $\sum_{a\in\cP}\log^2|x-a|$ therefore bounds the expected number of steps by $O((4R+1)(L^4+\Xm+1)^2)$. On exterior steps $r_{\mathrm{d}}(x)/|x|\ge0.6/200$ and $X$ stays positive. Applying the same estimate to $(\max(X,0))^2$, whose expectation cannot decrease on the other steps, bounds the expected number of exterior steps by $O(\Xm^2+1)$. Dividing by the two step limits gives $o(\rho)$, since $\Xm^2/\Jmax=O((\log W)^{-1/5})$.

After an interior part, the probability for unrestricted Brownian motion to reach $X=\Xm$ before $|x|=10R$ is at least
\[
 \frac{\Xp-\log(10R)}{\Xm-\log(10R)}\gg W/\Xm
\]
by harmonicity of $X$. On this event there can be no further interior part, even if the process stops earlier. This gives the first expectation by a geometric sum. After leaving the region of constant fraction at $a$, the probability of reaching $|x-a|=2e^{\Xp}$ before $|x-a|=R^{1/3}$ is at least
\[
 \frac{\tfrac13\log R}{\Xp+\log 2-\tfrac13\log R}\gg\log R/W.
\]
The larger circle cannot be reached in a step starting with $X<\Xp$, since $a=O(R)$ and $r_{\mathrm{d}}(x)\le |x|/200$. Thus on this event the interior part ends before the next entrance at $a$. Summing for the two endpoints proves the last assertion.
\end{proof}

\subsection{The exceptional turns}\label{sec:exterior}

For a term $F_S$ in \eqref{eq:terms} we use the following column in the exterior, on the continuous logarithm of that part of the path.
\begin{equation}\label{eq:choice}
 \widetilde Y_{F_S}(q)=
 \begin{cases}
 c_* Y_{F_S}(q),& X\le\Xs,\\
 c_*\big(Y_{F_S}(q)-a_k(F_S)E(x)\big),&
 X>\Xs,\quad |\Im q-2\pi k|\le\pi .
 \end{cases}
\end{equation}
We use the tie convention of \cref{sec:sector}. A step crossing the line $X=\Xs$ of \eqref{eq:switch} on turn $k$ can change the column only if $k\in S$. Farther to the right two neighboring sectors meet at a negative real value of $x$, where the exponential is small. The two crossings are shown in \cref{fig:sectors}. We use a separate shift for each $k\in S$ to handle the first one.

\begin{figure}[htbp]
\centering
\includegraphics[width=.92\linewidth]{figures/sectors.pdf}
\caption{An exterior path in the $q$-plane, from the end of an interior part to a merger at log radius $A'$. The common factor $c_*$ is suppressed and $F=F_S$. At $q_1$ a term retained in the comparison has $a_0(F)=0$, so the columns coincide. At $q_2$ their difference is a multiple of $E$ acting as zero.}
\label{fig:sectors}
\end{figure}

Let $\chi$ be smooth on $[0,\infty)$, with values in $[0,1]$, equal to one up to $1/2$ and zero from $1$ on. For each $k\in\cI$ put
\begin{equation}\label{eq:cutoff}
 \varrho_k=\frac{4|q-\Xs-\beta k|}{W},\qquad
 \varphi_k(q)=\chi(\varrho_k)\min\left(2,\frac{8\log(1/\varrho_k)}{\log W}\right),
\end{equation}
with value two at the center. The support lies in $\Xp+1<X<A-1$, and $\varphi_k>1$ for $|q-\Xs-\beta k|\le3W^{3/4}$. By the estimate of \IIref, (10.5),
\begin{equation}\label{eq:drift}
 \E\varphi_k(q')\le\varphi_k(q)+\epsilon_0,\qquad
 \epsilon_0=\frac{C_{\mathrm{cut}}}{W^2\log W}
\end{equation}
for an exterior step from $q$ to $q'$, conditionally on departure. In that estimate we translate the center to $\Xs+\beta k$ and take outer radius $W/4$. The change of the logarithmic coefficient to $8/\log W$ leaves the upper bound for the Laplacian on $1/2\le \varrho_k\le1$ of order $1/(W^2\log W)$, and the displacement in $q$ is less than one.

\begin{lemma}\label[lemma]{lem:exterior}
If $\sum_{k\in S}\varphi_k(q)<1$ at departure, the column \eqref{eq:choice} continues horizontally with a wide bound on the disk of radius $2r_{\mathrm{d}}(x)$ and acts at each endpoint as $\widetilde Y_{F_S}(q')$.
\end{lemma}

\begin{proof}
For a departure with $X\le\Xs$, \cref{lem:compact-bound} gives an upper bound $e^{\Xs+0.011}+\poly(L)$ for the logarithm of the norm before multiplication by $c_*$. This uses the polynomial bit bounds in \eqref{eq:terms} and the action of $\ts$ for at most $\Jmax+1$ turns. The first term is less than $-\log c_*$, so the multiplied column is wide. The same estimate holds for the compact lifts in the interior. For $X>\Xs$ the bound follows from \cref{lem:sector}, since $e^{\Xs-0.011}$ exceeds every fixed power of $W$.

If $|X-\Xs|\le2W^{3/4}$, every sector index $k$ met in the disk satisfies $|q-\Xs-\beta k|\le3W^{3/4}$. Thus $\varphi_k(q)>1$ by \eqref{eq:cutoff}, and $k\notin S$. The two formulas in \eqref{eq:choice} agree exactly by \eqref{eq:exception}. Farther left there is only the compact lift. Farther right the only change is between adjacent sectors, at an endpoint with $\Re x'\le-|x'|/2$. The difference is a multiple of $c_*E(x')$ whose last coordinate has depth at least
\[
 \lambda\left(\tfrac12\exp(W+W^{3/4}-0.011)-\poly(L)\right)>500T .
\]
Indeed $\lambda^{-1}$ is polynomial in $L$ and $W^{3/4}/\log L\to\infty$. The difference acts as zero by \eqref{eq:scalar}.
\end{proof}

\subsection{Comparison of the costs}

\begin{proof}[Proof of \cref{prop:harmonic}]
We prove the cost bound left after \eqref{eq:preimage}. Set $\eta=(i+1)M_0$ and start with $\theta=\theta_{i+1}$. At the beginning of an exterior part expand the generators of $\cL_\eta(\theta)$ by \eqref{eq:terms} and increase $\theta$ by one. Keep the same terms throughout that part. At the beginning of an interior part increase $\theta$ by one and use the generators of $\cV_\eta$ at this new range. The monomials of degree less than the new $d$ include every monomial of the preceding range. When the path returns to the exterior, only the generators of $\cL_\eta$ remain by \eqref{eq:ends}. Each type of part occurs at most $\Jmax+1$ times, so $\theta$ never exceeds $\theta_i$.

View a change of lists or fractions at a fixed point as a separate step. To each step assign a number $b_e$ as follows.
\[
 b_e=
 \begin{cases}
 d_0\epsilon_0 &\text{on a moving exterior step},\\
 2\sigma &\text{on entry to the interior, including an initial entry},\\
 C\sigma\log R/\Xp &\text{on a change of fractions near an endpoint of }I,\\
 0 &\text{otherwise},
 \end{cases}
\]
where $C$ is as in \eqref{eq:boundary}. At each node define the common fraction
\[
 \psi=\E\left[\one_{\mathrm{failure}}+
       \sum_{\text{remaining steps }e} b_e\,\middle|\,\text{past}\right].
\]
In particular $\E(\psi_{\mathrm{next}}\mid\text{past})=\psi-b_e$ on the next step. By \cref{lem:stops} its initial value satisfies
\begin{equation}\label{eq:initial}
 \psi_{\mathrm{init}}
 \le o(\rho)+\Jmax d_0\epsilon_0+
 O\left(\frac{\Xm}{W}
       \left(\sigma+\frac{W}{\log R}\frac{\sigma\log R}{\Xp}\right)\right)
 =o(\rho),
\end{equation}
since $\Jmax\epsilon_0=O((\log W)^{-2/5})$.

Initially we use $c_*$ times the desired list at fraction $\psi_{\mathrm{init}}$. During exterior parts we take \eqref{eq:choice} at fractions
\[
 \min\left(1,\psi+\sum_{k\in S}\varphi_k(q)\right).
\]
During interior parts we take $c_*$ times the compact lifts with the fractions \eqref{eq:green} or the common $\sigma$, adding $\psi$ before capping at one. A moving step ends with its current rule for the columns, followed at the same point by any change of rule. At a failure $\psi=1$, so the entire request vanishes.

We first verify inclusion of the earlier request in the later one at each change at a fixed point. At an exterior start all the $\varphi_k$ vanish, both at $X=A$ and at $\Xp\le X<\Xp+0.006$. At $X=A$ the expansion \eqref{eq:terms} holds on the same sectorial branch. On returning from the interior, it holds for the compact lifts and the fractions before expansion are at least $\psi$. An adjustment of the initial logarithm acts by a common integral translation $\ts^k$ preserving $\cL_\eta$.

At entry from the exterior the columns are compact and the point still satisfies $4R<|x|\le10R$. A power of $\ts$ puts them on the prescribed half-plane determination while preserving the monomial ranges. The new monomials of lower degree have fractions at most $\psi_{\mathrm{next}}+2\sigma=\psi$ by \eqref{eq:ends}. At an initial interior entry the same inclusion holds for \eqref{eq:fc}. Finally \eqref{eq:boundary} gives inclusion in either direction of change near an endpoint. All spanning coefficients here satisfy the rational size bound of \cref{sec:fibers}.

On an interior moving step $\psi$ is preserved in conditional mean, so \cref{lem:green} and its constant-fraction version give \eqref{eq:heat}. On an exterior moving step each column at a fraction less than one continues with the required action by \cref{lem:exterior}. Its expected fraction cannot increase by \eqref{eq:drift}, since $|S|=d_0$ and the mean decrease of $\psi$ is $d_0\epsilon_0$. A column starting at fraction one can be replaced by zero for this step and restored at the endpoint, which can only increase the terminal cost. Thus on each step, for the full request $\cS$,
\[
 \cost(\cS,\widehat{\mathcal D}(x))\le
       \E\cost(\cS_{\mathrm{next}},\widehat{\mathcal D}(x_{\mathrm{next}}))
\]
in mean.

The exact finite sampling after \eqref{eq:heat} preserves the conditional means of $\psi_{\mathrm{next}}$, the cutoffs and the fractions used on the disk. These are bounded measurable functions of the Brownian step and its past, independent of the predictions. At a given level we use zero columns off the set of nodes under comparison and the identity at stopped nodes, as in \IIref, \S7.7, following Proposition~7.13. Both the number of columns at a node and the number of levels are polynomially bounded in $L$, since only a bounded number of changes occur per moving step. The numerical inequalities on whole levels therefore telescope with negligible error by \IIref, \S7.3.

Every merger occurs in the exterior with $X=A'+o(1)$. The merger point and the old site agree to depth at least $4t_{10}$, hence have the same fiber identification. On a matching sectorial branch \cref{lem:sector} and Cauchy's estimate bound the differences of column values by $\exp(\poly(L)-r/\lambda)$, of depth greater than $500T$. A change at the negative ray acts trivially by the estimate in \cref{lem:exterior}. Changing to the logarithm at the old site applies $\ts^k$ with polynomial bit bounds and preserves both the range and divisibility by $g^{\eta-M_0}$. Since $\eta-M_0=iM_0$ and $\theta\le\theta_i$, the terminal request is contained in $c_*$ times the old request at zero shift. For this comparison we may fill out the complement of the merger event by arbitrary old sites and zero columns as in \IIref, \S10.5.

The terminal mean cost is consequently at most the old worst mean cost up to negligible error. At departure the fraction $\rho$ required in \eqref{eq:preimage} gives a subrequest of the initial one by \eqref{eq:initial}. Taking the worst mean over the new sites proves the proposition.
\end{proof}

\section{Proof of \texorpdfstring{\cref{thm:main}}{Theorem 1.1}}\label{sec:conclusion}

\begin{proof}
Under the assumption $P(\gamma,\delta)=0$ of \cref{sec:interpolation}, start at width $T$ on the first circle of log radius $A$. We take as data the sectorial request for $\cL_0(\theta_0)$. Its columns are wide by \cref{lem:sector}, and their number $b_{\mathrm{col}}$ is polynomial in $W$. Thus the initial cost is zero and the length in our units is at most
\[
 D_{\mathrm{init}}=b_{\mathrm{col}}\, b_0/b=L^{o(1)}
\]
by \eqref{eq:length}. The mesh is safe also at depth $r/2$ and $n_0/r=1+o(1)$. With a free representative of the fiber denominator at this depth, the initialization in \IIref, \S10.7, applies. In particular Lemma~7.6 there, with pad exponents $0.75$ and $0.6$, gives energy at most $200(n_0/r)D_{\mathrm{init}}\le400D_{\mathrm{init}}$.

For $i=0,\ldots,\ki-1$ we apply \cref{prop:arith} to \eqref{eq:round}, followed by \cref{prop:harmonic} at $\lambda_{i+1}$. With \eqref{eq:par} and \eqref{eq:scale}, the final width satisfies
\[
 h=T(1-\rho)^{2\ki},\qquad \log(T/h)=O(\rho\log L)=o(\log L).
\]
Thus $T/h$ satisfies the bound used in \cref{sec:circles} throughout. The iteration on representatives in the proof of \IIref, Theorem~10.7, applies to these two comparisons. Indeed, every graph operation, clip and reset uses the moving datum once, including the change of system in \eqref{eq:preimage}. The transfers average at the same buffer. Hence \IIref, Lemma~7.5, bounds the increase of the persistence defects of both signs by the defects of the auxiliary inputs alone, uniformly negligible at fine precision. Summation over $\ki$ rounds preserves this bound and Lemma~7.3 there gives flatness after reset. The numerical comparisons of energy, length and cost can now be summed at the precision of \cref{sec:obstruction}. We obtain data at \eqref{eq:final} of energy and worst mean length at most $L^2$ containing the request on $Y_{F_c}$ with sampling.

In $\cE(0)$ take the subconnection with $y$ supported on the $e_{00}$ coordinate of the block $(2R,2d_*)$ and $w$ free. Writing $y_0$ for this coordinate, its equations and the column \eqref{eq:fc} are
\[
 y_0'=0,\qquad w'=w+y_0,\qquad
 (y_0,w)=\beta^{2d_*}\big(1,e^{x-2R}-1\big)
\]
by \eqref{eq:rows} and \eqref{eq:last}. We take the preimage on this subconnection and then the image under the horizontal map
\[
 (y_0,w)\longmapsto e^{2R}\beta^{-2d_*}(y_0+w).
\]
Both graphs are free on the last complex mesh since the constants are wide there. The inclusion is injective in value coordinates, so neither operation increases length or energy up to negligible error. The selected column maps to $e^x$. This contradicts \cref{prop:obstruction} and proves \cref{thm:main}.
\end{proof}

\subsection*{AI Declaration}
The proof was discovered by OpenAI's GPT-6.3 Astra under the direction of the author. The manuscript and the Lean formalization were written by Anthropic's Claude Opus~5.5. The author takes full responsibility for the content.

\Needspace{30\baselineskip}

\end{document}